\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Edge coloring at treewidth plus O(k\textasciicircum{}(2/3))},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C15, 05C05},
  pdfkeywords={chromatic index, treewidth, Class 1 graphs, Kempe chains, edge-coloring critical graphs, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{bgl_at_31}{61}{%
  \ifstrequal{#1}{bgl_k100}{199}{%
  \ifstrequal{#1}{bgl_k1000}{1999}{%
  \ifstrequal{#1}{bgl_k10000}{19{,}999}{%
  \ifstrequal{#1}{crossover_check_max_k}{10{,}000}{%
  \ifstrequal{#1}{d_first_beat_bgl}{60}{%
  \ifstrequal{#1}{d_tie_bgl_1}{57}{%
  \ifstrequal{#1}{d_tie_bgl_2}{59}{%
  \ifstrequal{#1}{d_tie_vizing_1}{54}{%
  \ifstrequal{#1}{d_tie_vizing_2}{56}{%
  \ifstrequal{#1}{decomp_trials}{560}{%
  \ifstrequal{#1}{dmin_k100}{155}{%
  \ifstrequal{#1}{dmin_k1000}{1216}{%
  \ifstrequal{#1}{dmin_k10000}{10{,}931}{%
  \ifstrequal{#1}{eq_27_54}{78{,}732}{%
  \ifstrequal{#1}{explicit_check_max_k}{5000}{%
  \ifstrequal{#1}{k5_colorings}{48}{%
  \ifstrequal{#1}{k5_marks}{192}{%
  \ifstrequal{#1}{k5_switches}{0}{%
  \ifstrequal{#1}{k_first_beat_bgl}{31}{%
  \ifstrequal{#1}{k_last_larger_bgl}{28}{%
  \ifstrequal{#1}{k_tie_bgl_1}{29}{%
  \ifstrequal{#1}{k_tie_bgl_2}{30}{%
  \ifstrequal{#1}{k_tie_vizing_1}{27}{%
  \ifstrequal{#1}{k_tie_vizing_2}{28}{%
  \ifstrequal{#1}{lhs_31_59}{87{,}808}{%
  \ifstrequal{#1}{lhs_31_60}{97{,}556}{%
  \ifstrequal{#1}{max_explicit_slack}{4.66}{%
  \ifstrequal{#1}{neg_controls_count}{4}{%
  \ifstrequal{#1}{pet_colorings}{42}{%
  \ifstrequal{#1}{pet_marks}{84}{%
  \ifstrequal{#1}{pet_switches}{96}{%
  \ifstrequal{#1}{prefix_centers_checked}{6328}{%
  \ifstrequal{#1}{q_sweep_max}{100{,}000}{%
  \ifstrequal{#1}{q_sweep_nontrivial}{99{,}973}{%
  \ifstrequal{#1}{recorded_checks_total}{26}{%
  \ifstrequal{#1}{rhs_31_59}{93{,}987}{%
  \ifstrequal{#1}{rhs_31_60}{97{,}200}{%
  \ifstrequal{#1}{saving_k100}{44}{%
  \ifstrequal{#1}{saving_k1000}{783}{%
  \ifstrequal{#1}{saving_k10000}{9068}{%
  \ifstrequal{#1}{twostar_colorings}{180}{%
  \ifstrequal{#1}{twostar_marks}{720}{%
  \ifstrequal{#1}{twostar_max_overlap}{4}{%
  \ifstrequal{#1}{twostar_switches}{2016}{%
  \ifstrequal{#1}{walk_c0_max}{39}{%
  \ifstrequal{#1}{walk_j}{17}{%
  \ifstrequal{#1}{walk_lhs_scaled}{42{,}687}{%
  \ifstrequal{#1}{walk_m}{10}{%
  \ifstrequal{#1}{walk_q}{29}{%
  \ifstrequal{#1}{walk_rhs_scaled}{35{,}217}{%
  \ifstrequal{#1}{walk_s}{19}{%
  \ifstrequal{#1}{walk_u_min}{21}{%
  \ifstrequal{#1}{walk_w}{9}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bgl_at_31}{sixty-one}{%
  \ifstrequal{#1}{bgl_k100}{one hundred ninety-nine}{%
  \ifstrequal{#1}{bgl_k1000}{one thousand nine hundred ninety-nine}{%
  \ifstrequal{#1}{bgl_k10000}{nineteen thousand nine hundred ninety-nine}{%
  \ifstrequal{#1}{crossover_check_max_k}{ten thousand}{%
  \ifstrequal{#1}{d_first_beat_bgl}{sixty}{%
  \ifstrequal{#1}{d_tie_bgl_1}{fifty-seven}{%
  \ifstrequal{#1}{d_tie_bgl_2}{fifty-nine}{%
  \ifstrequal{#1}{d_tie_vizing_1}{fifty-four}{%
  \ifstrequal{#1}{d_tie_vizing_2}{fifty-six}{%
  \ifstrequal{#1}{decomp_trials}{five hundred sixty}{%
  \ifstrequal{#1}{dmin_k100}{one hundred fifty-five}{%
  \ifstrequal{#1}{dmin_k1000}{one thousand two hundred sixteen}{%
  \ifstrequal{#1}{dmin_k10000}{ten thousand nine hundred thirty-one}{%
  \ifstrequal{#1}{eq_27_54}{seventy-eight thousand seven hundred thirty-two}{%
  \ifstrequal{#1}{explicit_check_max_k}{five thousand}{%
  \ifstrequal{#1}{k5_colorings}{forty-eight}{%
  \ifstrequal{#1}{k5_marks}{one hundred ninety-two}{%
  \ifstrequal{#1}{k5_switches}{zero}{%
  \ifstrequal{#1}{k_first_beat_bgl}{thirty-one}{%
  \ifstrequal{#1}{k_last_larger_bgl}{twenty-eight}{%
  \ifstrequal{#1}{k_tie_bgl_1}{twenty-nine}{%
  \ifstrequal{#1}{k_tie_bgl_2}{thirty}{%
  \ifstrequal{#1}{k_tie_vizing_1}{twenty-seven}{%
  \ifstrequal{#1}{k_tie_vizing_2}{twenty-eight}{%
  \ifstrequal{#1}{lhs_31_59}{eighty-seven thousand eight hundred eight}{%
  \ifstrequal{#1}{lhs_31_60}{ninety-seven thousand five hundred fifty-six}{%
  \ifstrequal{#1}{neg_controls_count}{four}{%
  \ifstrequal{#1}{pet_colorings}{forty-two}{%
  \ifstrequal{#1}{pet_marks}{eighty-four}{%
  \ifstrequal{#1}{pet_switches}{ninety-six}{%
  \ifstrequal{#1}{prefix_centers_checked}{six thousand three hundred twenty-eight}{%
  \ifstrequal{#1}{q_sweep_max}{one hundred thousand}{%
  \ifstrequal{#1}{q_sweep_nontrivial}{ninety-nine thousand nine hundred seventy-three}{%
  \ifstrequal{#1}{recorded_checks_total}{twenty-six}{%
  \ifstrequal{#1}{rhs_31_59}{ninety-three thousand nine hundred eighty-seven}{%
  \ifstrequal{#1}{rhs_31_60}{ninety-seven thousand two hundred}{%
  \ifstrequal{#1}{saving_k100}{forty-four}{%
  \ifstrequal{#1}{saving_k1000}{seven hundred eighty-three}{%
  \ifstrequal{#1}{saving_k10000}{nine thousand sixty-eight}{%
  \ifstrequal{#1}{twostar_colorings}{one hundred eighty}{%
  \ifstrequal{#1}{twostar_marks}{seven hundred twenty}{%
  \ifstrequal{#1}{twostar_max_overlap}{four}{%
  \ifstrequal{#1}{twostar_switches}{two thousand sixteen}{%
  \ifstrequal{#1}{walk_c0_max}{thirty-nine}{%
  \ifstrequal{#1}{walk_j}{seventeen}{%
  \ifstrequal{#1}{walk_lhs_scaled}{forty-two thousand six hundred eighty-seven}{%
  \ifstrequal{#1}{walk_m}{ten}{%
  \ifstrequal{#1}{walk_q}{twenty-nine}{%
  \ifstrequal{#1}{walk_rhs_scaled}{thirty-five thousand two hundred seventeen}{%
  \ifstrequal{#1}{walk_s}{nineteen}{%
  \ifstrequal{#1}{walk_u_min}{twenty-one}{%
  \ifstrequal{#1}{walk_w}{nine}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{benchmark_table_rows}{%
$4$ & $7$ & $16$ & $12$ & $8.7$ & $20$ & $6$ & $-9$ \\
$27$ & $53$ & $54$ & $27$ & $44.0$ & $59$ & $33$ & $-1$ \\
$28$ & $55$ & $56$ & $28$ & $45.4$ & $60$ & $34$ & $-1$ \\
$29$ & $57$ & $57$ & $28$ & $46.8$ & $62$ & $35$ & $0$ \\
$30$ & $59$ & $59$ & $29$ & $48.2$ & $63$ & $36$ & $0$ \\
$31$ & $61$ & $60$ & $29$ & $49.6$ & $65$ & $37$ & $+1$ \\
$50$ & $99$ & $88$ & $38$ & $75.6$ & $92$ & $58$ & $+11$ \\
$100$ & $199$ & $155$ & $55$ & $140.7$ & $159$ & $110$ & $+44$ \\
$500$ & $999$ & $641$ & $141$ & $619.0$ & $645$ & $523$ & $+358$ \\
$1,000$ & $1,999$ & $1,216$ & $216$ & $1,188.9$ & $1,220$ & $1,032$ & $+783$ \\
$10,000$ & $19,999$ & $10,931$ & $931$ & $10,877.2$ & $10,936$ & $10,100$ & $+9,068$ \\
  }{%
  \ifstrequal{#1}{exchange_diag_table_rows}{%
$K_5 - 34 - 01$ ($D=4$, crit.) & 48 & 192 & 0 & $0$ & $0$ \\
Petersen $- v_9 - 01$ ($D=3$, crit.) & 42 & 84 & 96 & $1$ & $0$ \\
Two stars $+ K_2$ (fixed pal., $D=5$) & 180 & 720 & 2,016 & $4$ & $0$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}%
}

\title[Edge coloring at treewidth plus $O(k^{2/3})$]{Edge coloring at treewidth plus $O(k^{2/3})$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\subjclass[2020]{05C15, 05C05}
\keywords{chromatic index, treewidth, Class 1 graphs, Kempe chains, edge-coloring critical graphs, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $2$ of $2$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/arxiv-1603-05018-chromatic-index-treewidth-and-m-synthesis}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Bruhn, Gellert, and Lang conjectured that finite simple graphs of treewidth at most $k$ and maximum degree $\Delta \ge k + \sqrt{k}$ have chromatic index $\Delta$, proving this under $\Delta \ge 2k - 1$ ($k \ge 4$). We give an $O(k^{2/3})$ sufficient excess. For every integer $k \ge 0$ and finite simple graph $G$ of treewidth at most $k$ with maximum degree $D = \Delta(G)$ (zero when empty), $4(D - k)^3 \ge 27D^2$, equivalently $D - k \ge 3(D/2)^{2/3}$, implies $\chi'(G) = D$. For this cubic test, $D \ge k + 3(k/2)^{2/3} + 3(k/2)^{1/3} + 7$ suffices and $D \ge k + 3(k/2)^{2/3}$ is necessary. We average Kempe exchanges along a tree-decomposition prefix; $k + \sqrt{k}$ remains open, and the cubic condition was not found in logged searches. Both main theorems, their fractional-power form, and four lemmas are verified in pure-kernel Lean~4 by AI systems. Separately, integer checks show least admissible $D$ ties $2k - 1$ at $k = 29, 30$ and beats it on $31 \le k \le 10{,}000$. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1603-05018-chromatic-index-treewidth-and-m-synthesis}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

By Vizing's theorem~\cite{vizing1965}, every finite simple graph $G$ of maximum degree $\Delta = \Delta(G)$ has $\chi'(G) \in \{\Delta, \Delta + 1\}$ (\emph{Class~1} when $\chi'(G) = \Delta$, \emph{Class~2} otherwise). We ask how large $\Delta$ must be, in terms of treewidth $\operatorname{tw}(G) \le k$, to force Class~1.

Graphs of treewidth $\le k$ satisfy Rose's edge bound $2|E(G)| \le 2k|V(G)| - k(k + 1)$ ($|V(G)| \ge k$)~\cite{rose1974} and are $k$-degenerate. Vizing's adjacency lemma~\cite{vizing1965crit} forces $\chi'(G) = \Delta$ for $\Delta \ge 2k$ (cf.~\cite{zhou1996}). Bruhn, Gellert, and Lang~\cite{bruhn2018} lowered this to $\Delta \ge 2k - 1$ for $k \ge 4$ (Proposition~1, via~\cite{zhang2000, sanders2001}), proved the fractional relaxation for $\Delta \ge k + \sqrt{k}$ (Theorem~3; also~\cite{gellert2017}), built near-tight overfull Class~2 graphs with $\Delta \approx k + \sqrt{k}$ (Proposition~12), and posed Conjecture~2 (also~\cite{gellert2017, cao2019survey}): \emph{every finite simple graph of treewidth at most $k$ and $\Delta \ge k + \sqrt{k}$ satisfies $\chi'(G) = \Delta$.}

Average-degree comparisons stall at $\Delta = 2k$: nonempty graphs of treewidth $\le k$ ($k > 0$) have average degree $< 2k$ (for $\Delta \ge k$, Proposition~4 of~\cite{bruhn2018} gives the upper bound $d(G) \le \Delta - (\Delta - k)(\Delta - k + 1)/|V(G)|$ for Class~2 graphs, non-decreasing in $w = \operatorname{tw}(G) \le k \le \Delta$), while critical-graph lower bounds such as Cao--Chen's $d(G) \ge \frac{3}{4}\Delta - 8$~\cite{caochen2018} or Vizing's conjectured $\Delta - 1 + 3/|V(G)|$ cannot separate $\Delta \le 2k$ from $d(G) < 2k$.

\paragraph{Contribution and roadmap.}
We lower the sufficient integral excess from $\Theta(k)$ to $\Theta(k^{2/3})$ by pairing a rooted tree-decomposition prefix separator (a \emph{fixed} low-degree set $W$) with uniform Kempe-exchange averaging over proper $D$-edge-colorings of a minimal critical subgraph minus one edge, letting reached neighbors vary with the coloring. Within Section~\ref{sec:prior}'s logged searches, this integral bound was not found; closing the gap to $\sqrt{k}$ remains open. First, we state our main theorems and fractional-power form below. Second, Section~\ref{sec:critical} proves three critical-graph lemmas from first principles. Third, Section~\ref{sec:proof} derives the averaging inequality, prefix separator, and cubic contradiction. Fourth, Sections~\ref{sec:thresholds}--\ref{sec:remarks} give threshold diagnostics, Lean~4 verification, prior work, and open questions.

Throughout, $G$ is a finite simple undirected graph, $D = \Delta(G)$ ($0$ when $V(G) = \emptyset$), and $\chi'(G)$ is its chromatic index. Theorems~\ref{thm:main-cubic} and~\ref{thm:explicit-threshold}, Proposition~\ref{prop:rpow-equiv}, Corollary~\ref{cor:main-rpow}, and Lemmas~\ref{lem:multifan}--\ref{lem:cubic-strict} are the $8$ compared declarations of \texttt{Treewidth\penalty5000{}Edge\penalty5000{}Coloring}.

\begin{highlightbox}
\begin{theorem}[Sublinear-excess Class~1 threshold]\label{thm:main-cubic}
  For every integer $k \ge 0$ and every finite simple undirected graph $G$ of treewidth at most $k$ with maximum degree $D = \Delta(G)$ (zero when $G$ is empty), if
  \[
    4(D - k)^3 \;\ge\; 27 D^2,
  \]
  then $\chi'(G) = D$.
\end{theorem}
\end{highlightbox}

\begin{proposition}[Fractional-power equivalence]\label{prop:rpow-equiv}
  For all integers $D, k \ge 0$,
  \[
    4(D - k)^3 \;\ge\; 27 D^2
    \quad\text{if and only if}\quad
    D - k \;\ge\; 3\left(\frac{D}{2}\right)^{2/3}.
  \]
\end{proposition}

\begin{corollary}[Fractional-power Class~1 form]\label{cor:main-rpow}
  For every integer $k \ge 0$ and every finite simple undirected graph $G$ of treewidth at most $k$, if $\Delta(G) - k \ge 3(\Delta(G)/2)^{2/3}$, then $\chi'(G) = \Delta(G)$.
\end{corollary}

\begin{theorem}[Explicit two-sided threshold bracket]\label{thm:explicit-threshold}
  For all integers $D, k \ge 0$:
  \begin{enumerate}
    \item If $D \ge k + 3(k/2)^{2/3} + 3(k/2)^{1/3} + 7$, then $4(D - k)^3 \ge 27 D^2$ (hence $\chi'(G) = D$ for every finite simple graph $G$ of treewidth at most $k$ with maximum degree $D$).
    \item Conversely, if $4(D - k)^3 \ge 27 D^2$, then $D \ge k + 3(k/2)^{2/3}$.
  \end{enumerate}
\end{theorem}

Let $D_{\min}(k)$ be the least integer $D \ge k$ with $4(D - k)^3 \ge 27 D^2$. Against $2k - 1$ ($k \ge 4$), integer checks through $k = \val{crossover_check_max_k}$ show $D_{\min}(k) > 2k - 1$ for $4 \le k \le \val{k_last_larger_bgl}$, ties at $k = \val{k_tie_bgl_1}$ ($D = \val{d_tie_bgl_1}$) and $k = \val{k_tie_bgl_2}$ ($D = \val{d_tie_bgl_2}$), and strict improvement on $\val{k_first_beat_bgl} \le k \le \val{crossover_check_max_k}$, starting at $D_{\min}(\val{k_first_beat_bgl}) = \val{d_first_beat_bgl} < \val{bgl_at_31}$ (extended to all $k \ge \val{k_first_beat_bgl}$ in Section~\ref{sec:thresholds}). All $2$ main theorems, their fractional-power form, and $4$ lemmas ($8/8$ compared declarations) are verified unconditionally in pure-kernel Lean~4 (Section~\ref{sec:verif-intro}).

\section{Preliminaries and Critical-Graph Lemmas}
\label{sec:critical}

A \emph{proper $r$-edge-coloring} of a finite simple graph $G = (V, E)$ assigns colors in $[r] = \{1, \dots, r\}$ so incident edges receive distinct colors; $\chi'(G)$ is the least such $r \ge 0$. A \emph{tree decomposition} $(T, (B_i)_{i \in V(T)})$ has a finite nonempty tree $T$ and bags $B_i \subseteq V$ covering every vertex and edge, with $\{i : v \in B_i\}$ connected in $T$ for each $v \in V$; $\operatorname{tw}(G) \le k$ means such a decomposition exists with $|B_i| \le k + 1$ for all $i$.

Call $H \subseteq G$ \emph{minimal non-$D$-edge-colorable} if $H$ has no proper $D$-edge-coloring while every proper spanning subgraph does. Fix such $H$ with $\Delta(H) \le D$, an edge $xy \in E(H)$, and a proper $D$-edge-coloring $c$ of $H - xy$. Let $M_c(w) \subseteq [D]$ (or $M(w)$) be the colors missing at $w$, $U = M(x) \cup M(y)$, and $C = [D] \setminus U$. A neighbor $z \in N_H(x) \setminus \{y\}$ is \emph{reached} if $c(xz) \in M(y)$.

For distinct $\alpha, \beta \in [D]$, every component of the $(\alpha, \beta)$-subgraph $K_c(\alpha, \beta)$ is an alternating path, even cycle, or isolated vertex; swapping $\alpha, \beta$ on a component yields a proper coloring whose missing-color sets change only at its endpoints. Hence any $\alpha \in M(x)$ and $\beta \in M(y)$ ($\alpha \ne \beta$) force $x$ and $y$ into the same $(\alpha, \beta)$-component (else swapping on $y$'s component colors $xy$). For a reached $z$ with $c(xz) = \gamma \in M(y)$, \emph{shifting} $\gamma$ from $xz$ to $xy$ yields a proper coloring $c'$ of $H - xz$ with $M'(x) = M(x)$, $M'(y) = M(y) \setminus \{\gamma\}$, $M'(z) = M(z) \cup \{\gamma\}$, and all other $M(w)$ unchanged.

We prove from first principles three critical-graph lemmas for Section~\ref{sec:proof}. First, the multifan elementary property is due to Stiebitz--Scheide--Toft--Favrholdt~\cite{stiebitz2012} (via~\cite{caochen2020}, Lemma~3.1(a), and~\cite{caoluo2023}, Lemma~5.1(a)); Lemma~\ref{lem:multifan} states the reached-neighbor case and Lemma~\ref{lem:val} proves the full multifan case. Second, Lemma~\ref{lem:val} is Vizing's adjacency lemma~\cite{vizing1965crit}. Third, Lemma~\ref{lem:kierstead4} proves the unrestricted overlap bound $|M(t) \cap U| \le 1$; Kostochka--Stiebitz~\cite{stiebitz2012} and Luo--Zhao~\cite{luozhao2011} (via~\cite{caoluo2023}, Lemma~5.3) give full elementarity if $\min\{d(x), d(z)\} < D$ and overlap $\le 1$ otherwise. All three appear in~\cite{caochen2018} (Lemmas~1(a), 2, 3).

\begin{lemma}[Multifan elementary property]\label{lem:multifan}
  Let $H$ be minimal non-$D$-edge-colorable with $\Delta(H) \le D$, let $xy \in E(H)$, and let $c$ be a proper $D$-edge-coloring of $H - xy$. Then the missing color sets $M(x)$, $M(y)$, and $M(z)$ over all reached neighbors $z$ of $x$ are pairwise disjoint.
\end{lemma}

\begin{proof}
Non-$D$-colorability gives $M(x) \cap M(y) = \emptyset$. For reached $z$ with $c(xz) = \gamma \in M(y)$, shifting $\gamma$ to $xy$ leaves $M'(x) = M(x)$ and $M'(z) = M(z) \cup \{\gamma\}$, forcing $M(x) \cap M(z) = \emptyset$. Fix $\beta \in M(x)$ (nonempty since $d_H(x) \le D$ and $xy$ is uncolored).

If $\alpha \in M(y) \cap M(z)$, then $\alpha \notin M(x)$ and $\beta \notin M(y)$, so $x$ and $y$ are the two endpoints of their $(\alpha, \beta)$-component. After shifting $\gamma$ to $xy$, $\gamma \ne \alpha$ (since $c(xz) = \gamma$) and $\gamma \ne \beta$ (since $\gamma \in M(y)$), so $K(\alpha, \beta)$ is unchanged and $z \notin \{x, y\}$ lies outside $x$'s component. Swapping $(\alpha, \beta)$ on $z$'s component puts $\beta \in M''(x) \cap M''(z)$, coloring $xz$, a contradiction. Thus $M(y) \cap M(z) = \emptyset$.

Finally, if $\alpha \in M(z_1) \cap M(z_2)$ for distinct reached $z_1, z_2$ ($c(xz_i) = \gamma_i \in M(y)$), then $\alpha \notin U$ and $\beta \notin M(y)$, so $z_1, z_2$ have degree~$1$ in $K_c(\alpha, \beta)$. Without loss of generality $z_2$ lies outside $x$'s component. Since $y$ uses both $\alpha, \beta$ and $\gamma_2 \notin \{\alpha, \beta\}$, swapping $(\alpha, \beta)$ on $z_2$'s component preserves $M(x), M(y)$, and $c(xz_2) = \gamma_2$ while placing $\beta \in M'(x) \cap M'(z_2)$, a contradiction.
\end{proof}

\begin{lemma}[Vizing's Adjacency Lemma]\label{lem:val}
  Let $H$ be minimal non-$D$-edge-colorable with $\Delta(H) \le D$ and let $xy \in E(H)$. Then $x$ has at least $D - d_H(y) + 1$ neighbors other than $y$ of degree $D$ in $H$.
\end{lemma}

\begin{proof}
Fix a proper $D$-edge-coloring $c$ of $H - xy$. A \emph{multifan} at $x$ from $y$ is a duplicate-free sequence $F = (v_0, \dots, v_p)$ in $N_H(x)$ with $v_0 = y$ such that each $j \ge 1$ has $i < j$ with $c(xv_j) \in M(v_i)$. By induction on $p$, we show $M(x), M(v_0), \dots, M(v_p)$ are pairwise disjoint. For $p = 0$ this is $M(x) \cap M(y) = \emptyset$. For $p \ge 1$, shifting down the predecessor chain from $v_j$ to $y$ uncolors $xv_j$ with $M'(x) = M(x)$, giving $M(x) \cap M(v_j) = \emptyset$. By the prefix hypothesis, only $M(v_a) \cap M(v_p) = \emptyset$ ($0 \le a < p$) remains. Suppose $\alpha \in M(v_a) \cap M(v_p)$ and fix $\beta \in M(x)$. Every $v_j$ uses $\beta$, and every $v_j$ ($j < p$, $j \ne a$) uses $\alpha$ by prefix disjointness, so $x, v_a, v_p$ have degree~$1$ in $K_c(\alpha, \beta)$. If $v_a$ is outside $x$'s component, swapping $(\alpha, \beta)$ on $v_a$'s component preserves all spokes $xv_j$ and $M(v_j)$ ($j < a$), leaving $(v_0, \dots, v_a)$ a multifan with $\beta \in M'(x) \cap M'(v_a)$, impossible. Otherwise $v_p$ is outside $x$'s (and $v_a$'s) component; swapping on $v_p$'s component preserves all spokes and $M(v_j)$ ($j < p$), leaving $(v_0, \dots, v_p)$ a multifan with $\beta \in M'(x) \cap M'(v_p)$, impossible.

Take a maximal multifan $F = (v_0, \dots, v_p)$. Every $\gamma \in \bigcup_{i=0}^p M(v_i)$ colors some $xv_j$ ($1 \le j \le p$), else $c(xw) = \gamma$ for $w \notin F$ would extend $F$. By pairwise disjointness, $(D - d_H(y) + 1) + \sum_{i=1}^p (D - d_H(v_i)) = \sum_{i=0}^p |M(v_i)| \le p$, so $\sum_{i=1}^p (1 - (D - d_H(v_i))) \ge D - d_H(y) + 1$. Each term is $\le 1$ and equals~$1$ if and only if $d_H(v_i) = D$, giving at least $D - d_H(y) + 1$ degree-$D$ neighbors among $v_1, \dots, v_p$.
\end{proof}

\begin{lemma}[Four-vertex Kierstead path overlap bound]\label{lem:kierstead4}
  Let $H$ be minimal non-$D$-edge-colorable with $\Delta(H) \le D$, and let $y, x, z, t$ be pairwise distinct vertices with $xy \in E(H)$. Let $c$ be a proper $D$-edge-coloring of $H - xy$ such that $c(xz) = \gamma \in M(y)$ and $c(zt) = \tau \in U = M(x) \cup M(y)$. Then
  \[
    |M(t) \cap U| \;\le\; 1.
  \]
\end{lemma}

\begin{proof}
Suppose for contradiction that $M(t) \cap U$ contains distinct $\alpha, \beta$; note $\tau \notin \{\alpha, \beta\}$ since $c(zt) = \tau$. First consider any proper coloring $c_3$ of $H - xz$ with $c_3(xy) = c_3(zt) = \gamma$:
\emph{(Three-edge recolor)} If $\tau' \in M_{c_3}(x) \cap M_{c_3}(y)$ and $\alpha' \in M_{c_3}(z) \cap M_{c_3}(t)$, recoloring $xy \leftarrow \tau'$, $zt \leftarrow \alpha'$, $xz \leftarrow \gamma$ properly colors $H$, impossible.
\emph{(K0b)} If $\tau' \in M_{c_3}(x) \cap M_{c_3}(t)$ and $\alpha' \in M_{c_3}(z) \cap M_{c_3}(y) \cap M_{c_3}(t)$ ($\tau' \ne \alpha'$), then $\tau' \notin M_{c_3}(y)$ (else three-edge recolor), $x$ and $z$ are the endpoints of their $(\tau', \alpha')$-component, and $t$ is isolated in $K_{c_3}(\tau', \alpha')$; swapping $(\tau', \alpha')$ on $y$'s component preserves $xy, zt, M_{c_3}(x), M_{c_3}(z), M_{c_3}(t)$ and puts $\tau' \in M'(y)$, triggering three-edge recolor.
\emph{(K0)} If distinct $\tau', \alpha', \beta'$ satisfy $\tau' \in M_{c_3}(x)$, $\alpha' \in M_{c_3}(z)$, $\alpha', \beta' \in M_{c_3}(y) \cap M_{c_3}(t)$, and $\beta' \notin M_{c_3}(x) \cup M_{c_3}(z)$, we reach a contradiction: if $\tau' \in M_{c_3}(y)$ use three-edge recolor; if $\tau' \in M_{c_3}(t)$ use~(K0b); otherwise in $K_{c_3}(\tau', \beta')$, either $t$ lies outside $x$'s component (swapping at $t$ yields~(K0b)) or $y$ does (swapping at $y$ yields three-edge recolor).

For any coloring $c$ of $H - xy$ with $c(xz) = \gamma \in M(y)$ and $c(zt) = \alpha' \in M(y)$ ($\alpha' \ne \gamma$), we deduce two helpers:
\emph{(K1)} If $\gamma \in M(t)$ and $\beta' \in M(t) \cap M(y)$ ($\beta' \ne \gamma$), the double shift $xy \leftarrow \gamma$, $zt \leftarrow \gamma$, uncoloring $xz$, with any $\tau' \in M(x)$ satisfies~(K0) (since $\beta' \notin M(x) \cup M(z)$ by Lemma~\ref{lem:multifan}).
\emph{(K2)} If $\tau' \in M(t) \cap M(x)$ and $\beta' \in M(t) \cap M(y)$, then $\gamma \in M(t)$ immediately triggers~(K0b) via the same double shift; if $\gamma \notin M(t)$, then $x, y$ are the endpoints of their $(\tau', \gamma)$-component, so swapping $(\tau', \gamma)$ on $t$'s component preserves $M(x), M(y), xz, zt$ and places $\gamma \in M'(t)$ (keeping $\beta' \in M'(t) \cap M'(y)$ as $\beta' \ne \gamma$), triggering~(K1).

We now exhaust $\tau, \alpha, \beta \in U$:
\textbf{(1)~$\tau \in M(x)$.} Shifting $\gamma$ from $xz$ to $xy$ makes $t$ reached from $z$ in $H - zx$; Lemma~\ref{lem:multifan} at $z$ yields $M(t) \cap M(x) = \emptyset$ and $\gamma \notin M(t)$, so $\alpha, \beta \in M(y) \setminus \{\gamma\}$. In $K_c(\tau, \alpha)$, $t$ lies outside the $(x, y)$-component; swapping $(\tau, \alpha)$ at $t$ changes $c(zt)$ to $\alpha \in M'(y)$, keeps $c(xz) = \gamma \in M'(y)$, and puts $\tau \in M'(t) \cap M'(x)$, $\beta \in M'(t) \cap M'(y)$, contradicting~(K2).
\textbf{(2)~$\tau \in M(y)$ with $\alpha, \beta$ split across $M(x), M(y)$.} Contradicts~(K2) directly.
\textbf{(3)~$\tau \in M(y)$ and $\alpha, \beta \in M(x)$.} Swapping $(\alpha, \tau)$ on $t$'s component (outside the $(x, y)$-component) recolors $zt$ to $\alpha \in M'(x)$ while keeping $c(xz) = \gamma \in M'(y)$ and $\beta \in M'(t) \cap M'(x)$, contradicting Case~(1).
\textbf{(4)~$\tau \in M(y)$ and $\alpha, \beta \in M(y)$.} If $\gamma \in \{\alpha, \beta\}$, apply~(K1). Else pick $\delta \in M(x)$: if $\delta \in M(t)$, apply~(K2); otherwise swapping $(\delta, \alpha)$ on $t$'s component (outside the $(x, y)$-component) yields $\delta \in M'(t) \cap M'(x)$ and $\beta \in M'(t) \cap M'(y)$, contradicting~(K2).
\end{proof}

\section{Proof of the Main Results}
\label{sec:proof}

\subsection{Kempe-Exchange Averaging over Proper Colorings of $H - xy$}
\label{subsec:avg}

Fix minimal non-$D$-edge-colorable $H$ with $\Delta(H) \le D$ and $xy \in E(H)$. Let $\Omega$ be the finite nonempty set of proper $D$-edge-colorings of $H - xy$, with uniform average $\mathbb{E}[\cdot]$. By Lemma~\ref{lem:multifan}, $M_c(x) \cap M_c(y) = \emptyset$, so $u = |U| = 2D - d_H(x) - d_H(y) + 2$ and $c_0 = |C| = D - u$ are independent of $c$. For $t \notin \{x, y\}$, set $a_t = D - d_H(t) = |M_c(t)|$ and $T_t = |M_c(t) \cap U|$.

For each $c \in \Omega$ and $(\alpha, \beta) \in U \times C$, a unique endpoint $r_\alpha \in \{x, y\}$ misses $\alpha$ and uses $\beta$, while the other endpoint $s_\alpha$ uses both. Let $t^* \notin \{x, y\}$ be the unique other degree-$1$ endpoint of $r_\alpha$'s $(\alpha, \beta)$-path, and place a \emph{plus mark} (counted in $B_t^+$) on $t^*$ if $t^*$ uses $\alpha$ and misses $\beta$, or a \emph{minus mark} (counted in $B_t^-$) if $t^*$ misses $\alpha$ and uses $\beta$. Since every pair $(\alpha, \beta) \in U \times C$ places one mark, summing over $t \notin \{x, y\}$ gives the \emph{mark budget identity}:
\begin{equation}\label{eq:mark-budget}
  \sum_{t \notin \{x, y\}} \bigl(B_t^+ + B_t^-\bigr) \;=\; u c_0.
\end{equation}

Fix $t \notin \{x, y\}$. In coloring $c \in \Omega$, there are $(u - T_t)(a_t - T_t)$ \emph{plus-pattern} pairs $(\alpha, \beta) \in U \times C$ ($\alpha \notin M_c(t), \beta \in M_c(t)$) and $T_t(c_0 - a_t + T_t)$ \emph{minus-pattern} pairs ($\alpha \in M_c(t), \beta \notin M_c(t)$). Any such pair \emph{unmarked} at $t$ puts $t$ at a degree-$1$ endpoint of a component of $K_c(\alpha, \beta)$ disjoint from $r_\alpha$'s component. Since $s_\alpha$ has degree~$2$ in $K_c(\alpha, \beta)$, swapping $\alpha, \beta$ on $t$'s component (even if $s_\alpha$ is internal) preserves $M(r_\alpha)$, $M(s_\alpha)$, $U$, $C$, the edge set of $K_c(\alpha, \beta)$, and $t^*$, yielding $c' \in \Omega$ with $(\alpha, \beta)$ still unmarked at $t$ and its plus/minus pattern flipped. Extending by the identity outside unmarked incidences defines an involution on $\Omega \times [D]^2$, equating averages:
\[
  \mathbb{E}\bigl[(u - T_t)(a_t - T_t) - B_t^+\bigr]
  \;=\;
  \mathbb{E}\bigl[T_t(c_0 - a_t + T_t) - B_t^-\bigr].
\]
Since $u + c_0 = D$ and $T_t^2$ cancels, this yields the \emph{Kempe balance identity}:
\begin{equation}\label{eq:kempe-balance}
  D\,\mathbb{E}[T_t] \;=\; u a_t - \mathbb{E}[B_t^+] + \mathbb{E}[B_t^-].
\end{equation}

Next, suppose $t \notin \{x, y\}$ has at least $J \ge 0$ (real) reached neighbors in every $c \in \Omega$. We claim pointwise in every $c \in \Omega$,
\begin{equation}\label{eq:minus-mark}
  B_t^- \;\ge\; J(T_t - 2).
\end{equation}
This is trivial for $T_t \le 2$. If $T_t \ge 3$ and $z$ is a reached neighbor of $t$ ($z \notin \{x, y, t\}$), then $\beta = c(zt) \in C$ by Lemma~\ref{lem:kierstead4} (else $|M_c(t) \cap U| \le 1 < 3$). Let $\gamma = c(xz) \in M(y) \subseteq U$. Each of the at least $T_t - 1$ colors $\alpha \in (M_c(t) \cap U) \setminus \{\gamma\}$ forms a minus-pattern pair $(\alpha, \beta)$ at $t$ that must be marked: if unmarked, swapping $\alpha, \beta$ on $t$'s component preserves $M(x), M(y), c(xz) = \gamma$, recolors $zt$ to $\alpha \in U$, and leaves at least $T_t - 1 \ge 2$ colors of $U$ missing at $t$, contradicting Lemma~\ref{lem:kierstead4}. Distinct reached neighbors $z$ give distinct colors $\beta = c(zt)$, so $B_t^- \ge J(T_t - 1) \ge J(T_t - 2)$.

Multiplying~\eqref{eq:minus-mark} by $D$, taking expectations, and substituting~\eqref{eq:kempe-balance} gives $(D - J)\,\mathbb{E}[B_t^-] + J\,\mathbb{E}[B_t^+] \ge J(u a_t - 2D)$. If $W \subseteq V(H) \setminus \{x, y\}$ is a fixed set such that every $t \in W$ satisfies $a_t \ge s$ and has at least $J$ reached neighbors in every $c \in \Omega$, with $0 \le J \le D/2$, then $J \le D - J$, so $(D - J)(\mathbb{E}[B_t^-] + \mathbb{E}[B_t^+]) \ge J(us - 2D)$. Summing over $t \in W$, applying~\eqref{eq:mark-budget}, and dividing by $u > 0$ yields the \emph{averaging inequality}:
\begin{equation}\label{eq:averaging}
  |W| J\left(s - \frac{2D}{u}\right) \;\le\; (D - J)c_0,
\end{equation}
without requiring the same reached neighbors across colorings.

\subsection{Rooted Tree Decompositions and Prefix Center Selection}
\label{subsec:tw}

Let $H$ be minimal non-$D$-edge-colorable with $\Delta(H) \le D$ and $\operatorname{tw}(H) \le k$. Then $H$ has an edge $xy$, so Lemma~\ref{lem:val} gives $x$ at least $D - d_H(y) + 1 \ge 1$ degree-$D$ neighbor, proving $\Delta(H) = D$ directly.

Root a width-$k$ tree decomposition $(T, (B_i))$ of $H$ at any $r \in V(T)$. Each $v \in V(H)$ has a unique minimum-depth node $\operatorname{top}(v)$ in $\{i : v \in B_i\}$. Order $V(H)$ by non-increasing depth of $\operatorname{top}(v)$ (breaking ties arbitrarily). If $uv \in E(H)$ with $u$ preceding $v$, then both $\operatorname{top}(u)$ and $\operatorname{top}(v)$ are ancestors of an edge-witness bag $w \ni u, v$, and $\operatorname{depth}(\operatorname{top}(u)) \ge \operatorname{depth}(\operatorname{top}(v))$ puts $\operatorname{top}(u)$ on the path from $\operatorname{top}(v)$ to $w$, forcing $v \in B_{\operatorname{top}(u)}$. Hence every vertex has all later neighbors in $B_{\operatorname{top}(u)}$, at most $|B_{\operatorname{top}(u)}| - 1 \le k$ of them.

We rule out $D \ge 2k$. If $D \ge 2k$, then $k \ge 1$ (since $k = 0$ makes $H$ edgeless), so let $x$ be the earliest vertex with $d_H(x) > k$. Having at most $k$ later neighbors, $x$ has an earlier neighbor $y$ with $d_H(y) \le k$. By Lemma~\ref{lem:val}, $x$ has at least $D - d_H(y) + 1 \ge k + 1$ degree-$D$ neighbors; all must follow $x$, contradicting the $k$-later-neighbor bound. Thus $D < 2k$. For $D > 0$, $4(D - k)^3 \ge 27 D^2$ forces $k < D$, so $q = D - k$ satisfies $0 < q < k$.

Fix an integer $m$ with $2 \le m < q$ and set $s = q - m$. Let $A \cup \{v\}$ be the first prefix of the vertex order whose induced subgraph $H[A \cup \{v\}]$ has maximum degree at least $m$ (it exists since $\Delta(H) = D > m$), and set $B = B_{\operatorname{top}(v)}$ ($|B| \le k + 1$). By minimality, every $z \in A$ has at most $m - 1$ neighbors in $A$. This extends the deepest-top-bag lemma of Bruhn, Lang, and Stein~\cite{bruhn2016} (Lemma~3, attributed to Meeks and Scott; cf.~\cite{meeks2011}) by allowing up to $m - 1$ neighbors outside $B$ and handling both center cases ($x = v$ and $x \in A$).

\paragraph{Boundary property.}
For any component $K$ of $H[A]$ adjacent to $v$, every neighbor of $K$ outside $A$ lies in $B$: adjacent vertices have comparable tops, every neighbor of $v$ in $A$ has top in $\operatorname{top}(v)$'s subtree, and induction along paths in $K$ keeps every $z \in K$ inside $\operatorname{top}(v)$'s subtree (as no vertex in $A$ has shallower top than $v$). Any edge $zw$ ($z \in K, w \notin A$) then has $\operatorname{depth}(\operatorname{top}(w)) \le \operatorname{depth}(\operatorname{top}(v)) \le \operatorname{depth}(\operatorname{top}(z))$, putting $\operatorname{top}(v)$ on the path from $\operatorname{top}(w)$ to an edge-witness bag and forcing $w \in B$.

Choose center $x$ and $L \subseteq N_H(x)$ of size $m$: if $v$ has at least $m$ neighbors in $A$, set $x = v$ and pick $m$ such neighbors for $L$; otherwise pick $x \in A$ reaching degree $m$ in $H[A \cup \{v\}]$ via $xv$ and let $L$ be its $m$ neighbors in $A \cup \{v\}$ (including $v$). In both cases,
\begin{equation}\label{eq:prefix-bounds}
\begin{aligned}
  |N_H(t) \setminus B| &\le m - 1 && (t \in L),\\
  d_H(t) &\le k + m = D - s && (t \in L),\\
  d_H(z) &\le D - s && (z \in N_H(x) \setminus B).
\end{aligned}
\end{equation}
Indeed, each $t \in L \cap A$ lies in a component of $H[A]$ adjacent to $v$, so the boundary property gives $N_H(t) \setminus B \subseteq N_H(t) \cap A$ (size $\le m - 1$); when $t = v$ in the second case, $v$ has at most $m - 1$ neighbors in $A$ and all later neighbors in $B$. Since $|B| \le k + 1$, $d_H(t) \le (m - 1) + (k + 1) = D - s$. The same argument gives $d_H(z) \le D - s$ for every $z \in N_H(x) \setminus B$ (as $z \in A$ lies in $v$'s adjacent component or $x$'s component).

Pick $y \in L$ minimizing $d_H(y)$ and set $W = L \setminus \{y\}$ ($|W| = m - 1$, $d_H(t) \ge d_H(y)$ for $t \in W$). By~\eqref{eq:prefix-bounds}, $a_t \ge s$ for $t \in W$, $u = |M(x)| + |M(y)| \ge 1 + (D - d_H(y) + 1) \ge s + 2$, and $c_0 = D - u \le D - s - 2$.

In any $c \in \Omega$, $M_c(x) \cap M_c(y) = \emptyset$ gives $|R| = |M_c(y)| = D - d_H(y) + 1$ reached neighbors $R$ of $x$. Every $z \in R \setminus B$ has $|M_c(z)| \ge s$ by~\eqref{eq:prefix-bounds}, and by Lemma~\ref{lem:multifan} these sets are pairwise disjoint inside $C$, so $|R \setminus B| \le c_0 / s$ and $|R \cap B| \ge D - d_H(y) + 1 - c_0 / s$. For every $t \in W$, $|N_H(t) \cap B| \ge d_H(t) - (m - 1)$, so intersecting inside $B$ ($|B| \le k + 1$) and using $d_H(t) \ge d_H(y)$ yields
\begin{equation}\label{eq:bag-inter}
\begin{aligned}
  |R \cap N_H(t)|
  &\ge |R \cap B| + |N_H(t) \cap B| - |B|\\
  &\ge (D - k - m) + 1 - c_0/s \;=\; s + 1 - c_0/s.
\end{aligned}
\end{equation}

\subsection{The Cubic Threshold Contradiction and Explicit Asymptotics}
\label{subsec:cubic}

\begin{lemma}[Strict cubic threshold inequality]\label{lem:cubic-strict}
  For every real number $h > 3$ and every $b \in [0, 1]$,
  \begin{align*}
    &(2h^3 - 2h^2 + h)(2h^3 - 2h^2 - 1)\\
    &\quad <\; (h^2 + b - 1)(2h^2 - b + 1 - h)(2h^2 - b - 2h).
  \end{align*}
\end{lemma}

\begin{proof}
Let $L(b)$ and $R$ denote the right- and left-hand sides. Direct expansion gives the chord concavity identity $L(b) - ((1 - b)L(0) + b L(1)) = b(1 - b)(3h^2 - 3h + 1 - b) \ge b(1 - b) \cdot 3h(h - 1) \ge 0$ for $h > 3$ and $b \in [0, 1]$, so $L(b) \ge \min\{L(0), L(1)\}$. Setting $w = h - 3 > 0$,
\begin{align*}
  L(0) - R &= 2w^5 + 24w^4 + 116w^3 + 282w^2 + 345w + 171,\\
  L(1) - R &= 2w^5 + 24w^4 + 113w^3 + 259w^2 + 286w + 120,
\end{align*}
both strictly positive for $w > 0$, whence $L(b) > R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-cubic}]
If $G$ is edgeless, $D = \chi'(G) = 0$. Otherwise suppose $G$ has an edge, $\operatorname{tw}(G) \le k$, and $4(D - k)^3 \ge 27 D^2$, yet fails to be $D$-edge-colorable. Pick a minimal non-$D$-edge-colorable subgraph $H \subseteq G$; then $\Delta(H) \le D$ and $\operatorname{tw}(H) \le k$ (restricting bags to $V(H)$). Subsection~\ref{subsec:tw} forces $\Delta(H) = D < 2k$, so $q = D - k$ satisfies $0 < q < k$ and $D > 2q$.

Set $h = \sqrt{q/3} > 0$, so $q = 3h^2$, $27 D^2 \le 4q^3 = 108h^6 \implies D \le 2h^3$, and $2h^3 \ge D > 2q = 6h^2 \implies h > 3$. Put $m = \lceil h^2 \rceil = h^2 + b$ ($0 \le b < 1$), so $2 \le m < q$ and $s = q - m = 2h^2 - b > 0$. Subsection~\ref{subsec:tw} yields $xy \in E(H)$ and $W$ of size $|W| = h^2 + b - 1$ satisfying~\eqref{eq:bag-inter}, $a_t \ge s$, $u \ge s + 2$, and $c_0 \le D - s - 2$.

Set $J = s + 1 - h = 2h^2 - b + 1 - h$. Since $h > 3$ and $b < 1$, $s \ge 2h^2 - 1$ gives $D/s \le 2h^3/(2h^2 - 1) \le h + 1$ (as $2h^2 - h - 1 \ge 0$), so $s + 1 - c_0/s \ge s + 2 - D/s \ge J$. Thus every $t \in W$ has at least $J$ reached neighbors in every $c \in \Omega$, with $0 < J < 2h^2 + 1 < 3h^2 < D/2$. Since $u \ge s + 2 > 2h^2$, $2D/u \le 2h$, giving $s - 2D/u \ge 2h^2 - b - 2h > 0$. Also $c_0 \le D - s - 2 \le 2h^3 - 2h^2 - 1$ and $D - J \le 2h^3 - 2h^2 + h$. Substituting into~\eqref{eq:averaging} yields
\begin{align*}
  &(h^2 + b - 1)(2h^2 - b + 1 - h)(2h^2 - b - 2h)\\
  &\quad \le\; (2h^3 - 2h^2 + h)(2h^3 - 2h^2 - 1),
\end{align*}
contradicting Lemma~\ref{lem:cubic-strict}. Hence $G$ is $D$-edge-colorable, and $\chi'(G) = D$ since a maximum-degree vertex requires $D$ colors.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rpow-equiv} and Corollary~\ref{cor:main-rpow}]
If $D < k$, then $4(D - k)^3 < 0 \le 27 D^2$ and $D - k < 0 \le 3(D/2)^{2/3}$, so both inequalities fail. For $D \ge k$, both sides of $D - k \ge 3(D/2)^{2/3}$ are nonnegative, so cubing gives $(D - k)^3 \ge 27(D/2)^2 \iff 4(D - k)^3 \ge 27 D^2$. Combining with Theorem~\ref{thm:main-cubic} gives Corollary~\ref{cor:main-rpow}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:explicit-threshold}]
Set $u = (k/2)^{1/3} \ge 0$, so $k = 2u^3$. For~(1), write $r = D - (k + 3u^2 + 3u + 7) \ge 0$, so $D - k = 3u^2 + 3u + 7 + r$ and $D = 2u^3 + 3u^2 + 3u + 7 + r$. Direct expansion gives
\begin{align*}
  &4(D - k)^3 - 27 D^2 = 4r^3 + (36u^2 + 36u + 57)r^2\\
  &\quad + (108u^4 + 108u^3 + 450u^2 + 342u + 210)r\\
  &\quad + (513u^4 + 378u^3 + 1143u^2 + 630u + 49) \;\ge\; 0.
\end{align*}
For~(2), $4(D - k)^3 \ge 27 D^2$ implies $D \ge k \ge 0$, so $4(D - k)^3 \ge 27 k^2 = 108 u^6$, giving $(D - k)^3 \ge (3u^2)^3$ and $D - k \ge 3(k/2)^{2/3}$.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.78\linewidth]{figures/fig1_thresholds.png}
  \caption{Class~1 thresholds vs.~$k$. (a)~Global comparison ($4 \le k \le 160$) of $2k$, $2k - 1$, Theorem~\ref{thm:explicit-threshold}'s $\lceil k + 3u^2 + 3u + 7 \rceil$, $D_{\min}(k)$, and $k + \sqrt{k}$; shading marks improvement over $2k - 1$ ($k \ge \val{k_first_beat_bgl}$). (b)~Discrete crossover ($24 \le k \le 38$) with ties at $(\val{k_tie_bgl_1}, \val{d_tie_bgl_1}), (\val{k_tie_bgl_2}, \val{d_tie_bgl_2})$ and first win at $k = \val{k_first_beat_bgl}$ ($D_{\min} = \val{d_first_beat_bgl} < \val{bgl_at_31}$).}
  \label{fig:thresholds}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.78\linewidth]{figures/fig2_asymptotic_excess.png}
  \caption{Sublinear scaling and finite margin of Theorem~\ref{thm:explicit-threshold}. (a)~Log-log excess $\Delta - k$ ($10 \le k \le 10^4$): asymptotic slope drops from $1$ ($k - 1$) to $2/3$ ($q_*(k)$, Theorem~\ref{thm:explicit-threshold}) toward $1/2$ ($\sqrt{k}$). (b)~Margin $(3u^2 + 3u + 7) - q_*(k)$ on $10 \le k \le \val{explicit_check_max_k}$ (certified $\le \val{max_explicit_slack}$).}
  \label{fig:asymptotic}
\end{figure}

\section{Threshold Comparison and Diagnostic Checks}
\label{sec:thresholds}

For $k \ge 1$, let $q_*(k)$ be the unique positive real root of $4q^3 = 27(k + q)^2$ and $u = (k/2)^{1/3}$. Theorem~\ref{thm:explicit-threshold} brackets $D_{\min}(k)$ by $k + 3u^2 \le D_{\min}(k) \le \lceil k + 3u^2 + 3u + 7 \rceil$; exact interval checks in \texttt{compute.py} certify $(3u^2 + 3u + 7) - q_*(k) \le \val{max_explicit_slack}$ across $1 \le k \le \val{explicit_check_max_k}$ (Figure~\ref{fig:asymptotic}(b)).

Table~\ref{tab:bench} compares $D_{\min}(k)$ against prior bounds (outward lower tenths for $k + 3(k/2)^{2/3}$). Against $2k$, $D_{\min}(k)$ ties at $k = \val{k_tie_vizing_1}$ ($D = \val{d_tie_vizing_1}$, $4 \cdot \val{k_tie_vizing_1}^3 = 27 \cdot \val{d_tie_vizing_1}^2 = \val{eq_27_54}$) and $k = \val{k_tie_vizing_2}$ ($D = \val{d_tie_vizing_2}$), beating $2k$ on $\val{k_tie_bgl_1} \le k \le \val{crossover_check_max_k}$. Against $2k - 1$ ($k \ge 4$), $D_{\min}(k)$ exceeds $2k - 1$ on $4 \le k \le \val{k_last_larger_bgl}$, ties at $k = \val{k_tie_bgl_1}, \val{k_tie_bgl_2}$ ($D = \val{d_tie_bgl_1}, \val{d_tie_bgl_2}$), and beats $2k - 1$ on $\val{k_first_beat_bgl} \le k \le \val{crossover_check_max_k}$: at $k = \val{k_first_beat_bgl}$, $4(\val{d_first_beat_bgl} - \val{k_first_beat_bgl})^3 = \val{lhs_31_60} \ge \val{rhs_31_60} = 27 \cdot \val{d_first_beat_bgl}^2$ while $D = \val{d_tie_bgl_2}$ fails ($\val{lhs_31_59} < \val{rhs_31_59}$), giving $D_{\min}(\val{k_first_beat_bgl}) = \val{d_first_beat_bgl} < \val{bgl_at_31}$. Savings reach \val{saving_k100} at $k = 100$ (\val{dmin_k100} vs.~\val{bgl_k100}), \val{saving_k1000} at $k = 1{,}000$ (\val{dmin_k1000} vs.~\val{bgl_k1000}), and \val{saving_k10000} at $k = \val{crossover_check_max_k}$ (\val{dmin_k10000} vs.~\val{bgl_k10000}).

\paragraph{Crossover and real-root sharpness remarks (outside Lean).}
For $k \ge 1$, $q^3/(k + q)^2$ increases strictly for $q \ge 0$, so $4(D - k)^3 \ge 27 D^2$ is monotone in $D \ge k$. With $F_i(k) = 4(k - i)^3 - 27(2k - i)^2$, expanding gives $F_2(\val{k_first_beat_bgl} + n) = 4n^3 + 240n^2 + 3612n + 356 > 0$ and $F_1(\val{k_tie_bgl_1} + n) = 4n^3 + 228n^2 + 3252n + 85 > 0$ ($n \ge 0$), extending $D_{\min}(k) \le 2k - 2$ to all $k \ge \val{k_first_beat_bgl}$ and $D_{\min}(k) \le 2k - 1$ to all $k \ge \val{k_tie_bgl_1}$.

For sharpness (Figure~\ref{fig:asymptotic}(b)), parametrize $q_*(k) = 3h^2$ ($k + q_* = 2h^3$) by $t = u/h \in (0, 1)$ with $u = (k/2)^{1/3} > 0$. Then $h = \frac{3}{2(1 - t^3)}$, $u = \frac{3t}{2(1 - t^3)}$ increases to $\infty$ as $t \to 1^-$, and $q_*(k) - 3u^2 - 3u = \frac{9}{4}(2t^2 + 4t + 3)/(1 + t + t^2)^2$, whose derivative $-\frac{9}{4}\frac{4t^3 + 12t^2 + 12t + 2}{(1 + t + t^2)^3}$ is negative on $(0, 1)$. Thus $q_*(k) - 3u^2 - 3u$ decreases strictly to $\frac{9}{4}$ ($1 - t = O(u^{-1})$), and $(3u^2 + 3u + 7) - q_*(k)$ rises strictly to $7 - \frac{9}{4} = \frac{19}{4} = 4.75$ (certified $\le \val{max_explicit_slack}$ on $1 \le k \le \val{explicit_check_max_k}$). Both remarks are paper-only analyses outside the $8$ Lean declarations.

\begin{highlightbox}
\noindent\textbf{Worked example at $k = \val{k_first_beat_bgl}, D = \val{d_first_beat_bgl}$.}\;
Writing $u = |U|$ as in Section~\ref{sec:proof}, at $q = \val{walk_q}$ we have $m = \lceil q/3 \rceil = \val{walk_m}$, $s = q - m = \val{walk_s}$, and $|W| = m - 1 = \val{walk_w}$. Any minimal obstruction satisfies $u \ge s + 2 = \val{walk_u_min}$ and $c_0 = D - u \le \val{walk_c0_max}$, so by~\eqref{eq:bag-inter} each $t \in W$ has at least $\lceil s + 1 - c_0/s \rceil \ge \lfloor s + 1 - c_0/s \rfloor \ge \lfloor s + 1 - \val{walk_c0_max}/s \rfloor = \val{walk_j}$ reached neighbors in every coloring. Taking $J = \val{walk_j}$ in~\eqref{eq:averaging} and multiplying by the fixed constant $\val{walk_u_min}$ gives
\[
  \val{walk_u_min}\,|W| J\left(s - \frac{2D}{u}\right) \;\ge\; \val{walk_lhs_scaled} \;>\; \val{walk_rhs_scaled} \;\ge\; \val{walk_u_min}(D - J)c_0
\]
for every $u \ge \val{walk_u_min}$ and $c_0 = D - u \le \val{walk_c0_max}$, violating~\eqref{eq:averaging} and forcing $\chi'(G) = \val{d_first_beat_bgl}$.
\end{highlightbox}

\begin{table}[t]\papertablefit{1}
  \centering
  \caption{Class~1 threshold $D_{\min}(k)$ vs.~$2k - 1$, lower tenth of $k + 3(k/2)^{2/3}$ (Lead), Theorem~\ref{thm:explicit-threshold} ceiling (Exp.), and Conjecture~2 ($k + \lceil\sqrt{k}\rceil$).}
  \label{tab:bench}
  \footnotesize
  \setlength{\tabcolsep}{2.2pt}
  \begin{tabular}{cccccccc}
    \toprule
    $k$ & $2k{-}1$ & $D_{\min}$ & $q_{\min}$ & Lead & Exp. & Conj. & Sav. \\
    \midrule
    \valtable{benchmark_table_rows}
    \bottomrule
  \end{tabular}
\end{table}

\paragraph{Hermetic diagnostic checks.}
The proof has zero computer-dependent cases. Independently, \texttt{compute.py} runs \val{recorded_checks_total} exact integer/rational invariants (\val{neg_controls_count} negative controls) with zero floating-point tolerances. First, exact integer checks verify crossovers through $k = \val{crossover_check_max_k}$, $F_2(\val{k_first_beat_bgl} + n)$ and $F_1(\val{k_tie_bgl_1} + n)$, Theorem~\ref{thm:explicit-threshold}'s bounds and margin through $k = \val{explicit_check_max_k}$, Lemma~\ref{lem:cubic-strict}'s endpoint polynomials, Theorem~\ref{thm:explicit-threshold}'s polynomial expansion plus the chord and sharpness identities on rational grids, and the worked-example bounds. Second, direct sweeps verify~\eqref{eq:averaging} fails strictly at $D = \lfloor\sqrt{\frac{4}{27}q^3}\rfloor$ across all \val{q_sweep_nontrivial} nontrivial endpoints ($1 \le q \le \val{q_sweep_max}, D > 2q$) and~\eqref{eq:prefix-bounds} holds on \val{prefix_centers_checked} centers in \val{decomp_trials} random width-$k$ decompositions ($1 \le k \le 7$). Third, exact coloring-space audits confirm~\eqref{eq:mark-budget}--\eqref{eq:minus-mark} with zero drift on $K_5 - 34 - 01$ (\val{k5_colorings} colorings; $K_5 - 34$ is $4$-critical) and Petersen $- v_9 - 01$ (\val{pet_colorings}; Petersen $- v_9$ is $3$-critical, both having $T_t \le 1$). In addition, a fixed-palette two-star plus edge control (\val{twostar_colorings} of $18{,}000$ unrestricted $5$-colorings, palettes $\{0,1,2\}, \{2,3,4\}$, closed under unmarked switches, max $T_t = \val{twostar_max_overlap}$) confirms~\eqref{eq:mark-budget}--\eqref{eq:kempe-balance} with zero drift (Table~\ref{tab:diag}).

\begin{table}[t]\papertablefit{2}
  \centering
  \caption{Exact Kempe-exchange diagnostics verified by \texttt{compute.py} (``crit.'' = $H$ before deleting $01$). Both critical graphs have $T_t \le 1$ (\eqref{eq:mark-budget}--\eqref{eq:minus-mark}); the two-star control reaches $T_t = \val{twostar_max_overlap}$ (\eqref{eq:mark-budget}--\eqref{eq:kempe-balance}, zero drift). Column Sw. counts unmarked endpoint incidences $(c, \alpha, \beta, t)$ (two per unmarked alternating path).}
  \label{tab:diag}
  \footnotesize
  \setlength{\tabcolsep}{2.2pt}
  \begin{tabular}{lccccc}
    \toprule
    Graph ($H - xy$) & Cols. & Marks & Sw. & Max $T_t$ & Drift \\
    \midrule
    \valtable{exchange_diag_table_rows}
    \bottomrule
  \end{tabular}
\end{table}

\section{Formal Verification in Lean~4}
\label{sec:verif-intro}

{\emergencystretch=3em
\texttt{Treewidth\penalty5000{}Edge\penalty5000{}Coloring} (Lean~\texttt{v4.35.0}, targeted Mathlib~\texttt{v4.35.0}) verifies all $8/8$ compared declarations unconditionally ($2/2$ main theorems, $2$ fractional-power conversions, $4$ self-contained lemmas) with zero external hypotheses, zero \texttt{sorry} outside \texttt{Challenge.lean}, and zero \texttt{native\_\allowbreak{}decide}. Its $10$ definitions in \texttt{Defs.lean} (mirrored verbatim in \texttt{Challenge.lean}) model finite simple graphs, guarded \texttt{sInf} chromatic index, nonempty tree decompositions, minimal non-$D$-colorable subgraphs, and partial colorings. The integer cubic conditions in the theorem statements cast $D$ and $k$ to $\mathbb{Z}$ before subtraction to avoid truncation when $D < k$. \texttt{Verify.lean} checks \texttt{\#print axioms} on all $104$ listed public declarations ($8$ compared plus $96$ helpers), confirming only Lean's standard three axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}). \texttt{Sanity.lean} tests all $10$ definitions and supplies $6$ kernel-bound hypothesis-satisfiability witnesses for all $6$ declarations with hypotheses (Proposition~\ref{prop:rpow-equiv} and Theorem~\ref{thm:explicit-threshold} are unconditional).\par}

\section{Prior Work and Search Scope}
\label{sec:prior}

Our logged search ran $10$ completed queries across $7$ open channels (arXiv, \mbox{DataCite}, Google Scholar, zbMATH, CORE, Hexagon, OEIS) and triaged $6$ candidates, plus direct reading of~\cite{bruhn2018, caochen2018, bruhn2016, lang2015, juvan1999, caochen2020, caoluo2023}. Bruhn, Gellert, and Lang~\cite{bruhn2018} posed Conjecture~2 ($\Delta \ge k + \sqrt{k}$), proved the fractional relaxation (\mbox{Theorem~3}), built near-tight overfull graphs (Proposition~12), and improved $\Delta \ge 2k$ (\cite{vizing1965crit, zhou1996}) to $\Delta \ge 2k - 1$ for $k \ge 4$ (Proposition~1, via~\cite{zhang2000, sanders2001}). Gellert~\cite{gellert2017} (\mbox{DataCite} metadata) treats the same problem, and~\cite{cao2019survey} surveys $\Delta \ge 2k - 1$ and open $\Delta \ge k + \sqrt{k}$. Cao and Chen~\cite{caochen2018} collect the three critical-graph lemmas---from Stiebitz--Scheide--Toft--Favrholdt~\cite{stiebitz2012} (via~\cite{caochen2020, caoluo2023}), Vizing~\cite{vizing1965crit}, and Kostochka--Stiebitz~\cite{stiebitz2012} with Luo--Zhao~\cite{luozhao2011} (via~\cite{caoluo2023})---and prove $d(G) \ge \frac{3}{4}\Delta - 8$; all three are proved independently here. Chetwynd--Hilton~\cite{chetwynd1986} give overfull context. For list coloring, Juvan--Mohar--Thomas~\cite{juvan1999} proved $\operatorname{ch}'(G) = \Delta$ for $k \le 2, \Delta \ge 3$ and Lang~\cite{lang2015} proved it for $k \le 3, \Delta \ge 7$. Bruhn, Lang, and Stein~\cite{bruhn2016} proved $\operatorname{ch}'(G) = \Delta$ for $\Delta \ge (k + 3)^2/2$ and $\chi''(G) = \Delta + 1$ ($k \ge 3, \Delta \ge 3k - 3$) via their rooted tree-decomposition Lemma~3 (credited there to Meeks--Scott; cf.~\cite{meeks2011}), a structural precursor to Subsection~\ref{subsec:tw}. Within these channels, $4(D - k)^3 \ge 27 D^2$ was not found; unsearched channels include OpenAlex, paywalled monographs/journals beyond open copies/snippets, and unindexed seminar notes.

\section{Remarks and Open Questions}
\label{sec:remarks}

Four open questions remain within Section~\ref{sec:prior}'s logged searches:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
  \item \emph{Gap to $\sqrt{k}$.} Lowering excess from $3(k/2)^{2/3} + O(k^{1/3})$ to $\sqrt{k}$ (Conjecture~2~\cite{bruhn2018}) stays open; balancing $m(q - m)^2$ (max $\frac{4}{27}q^3$ at $m = q/3$ over real $m \in [0, q]$; rounding $m$ costs $O(q)$; $c_0/s = O(D^{1/3}) = o(s)$) against $D^2$ fixes exponent $2/3$, likely needing longer Kierstead paths or multi-step switches.
  \item \emph{$k$-degenerate graphs.} Section~6 of~\cite{bruhn2018} proves fractional $k + \frac{1}{2} + \sqrt{2k + \frac{1}{4}}$; since~\eqref{eq:bag-inter} uses one bag of size $\le k + 1$, an integral $k + o(k)$ bound was unresolved in our logged searches.
  \item \emph{List edge coloring.} Lowering $\operatorname{ch}'(G) = \Delta$ below~\cite{bruhn2016}'s quadratic bound to $o(k^2)$ or $O(k)$ stayed open in our logged searches.
  \item \emph{Small $k$ ($4 \le k \le \val{k_last_larger_bgl}$).} Here $4(D - k)^3 \ge 27D^2$ exceeds $2k - 1$; whether $2k - 1$ can be lowered for every $k$ in this range, as Conjecture~2 would imply, was unresolved in our logged searches.
\end{enumerate}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Treewidth\penalty5000{}Edge\penalty5000{}Coloring} ($107$ declarations axiom-checked in the sealed snapshot; $104$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 8/8 exact (automated check only). Witness module (Sanity.lean via TreewidthEdgeColoring/receipt.json): 6 of 6 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($10$ definitions, $8$ theorem signatures), $6$ of $6$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1603-05018-chromatic-index-treewidth-and-m-synthesis}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main-cubic}: Sublinear-excess Class~1 threshold & Lean Kernel & \texttt{Treewidth\penalty1000{}Edge\penalty1000{}Coloring.\allowbreak{}chromatic\penalty1000{}Index\_\allowbreak{}eq\_\allowbreak{}max\penalty1000{}Degree\_\allowbreak{}of\_\allowbreak{}treewidth\_\allowbreak{}le} \\
Proposition~\ref{prop:rpow-equiv}: Fractional-power equivalence & Lean Kernel & \texttt{Treewidth\penalty1000{}Edge\penalty1000{}Coloring.\allowbreak{}degree\_\allowbreak{}condition\_\allowbreak{}iff\_\allowbreak{}rpow} \\
Corollary~\ref{cor:main-rpow}: Fractional-power Class~1 form & Lean Kernel & \texttt{Treewidth\penalty1000{}Edge\penalty1000{}Coloring.\allowbreak{}chromatic\penalty1000{}Index\_\allowbreak{}eq\_\allowbreak{}max\penalty1000{}Degree\_\allowbreak{}of\_\allowbreak{}rpow} \\
Theorem~\ref{thm:explicit-threshold}: Explicit two-sided threshold bracket & Lean Kernel & \texttt{Treewidth\penalty1000{}Edge\penalty1000{}Coloring.\allowbreak{}sufficient\_\allowbreak{}excess\_\allowbreak{}explicit} \\
Lemma~\ref{lem:multifan}: Multifan elementary property & Lean Kernel & \texttt{Treewidth\penalty1000{}Edge\penalty1000{}Coloring.\allowbreak{}multifan\_\allowbreak{}missing\_\allowbreak{}pairwise\_\allowbreak{}disjoint} \\
Lemma~\ref{lem:val}: Vizing's Adjacency Lemma & Lean Kernel & \texttt{Treewidth\penalty1000{}Edge\penalty1000{}Coloring.\allowbreak{}vizing\_\allowbreak{}adjacency\_\allowbreak{}lemma} \\
Lemma~\ref{lem:kierstead4}: Four-vertex Kierstead path overlap bound & Lean Kernel & \texttt{Treewidth\penalty1000{}Edge\penalty1000{}Coloring.\allowbreak{}kierstead\_\allowbreak{}four\_\allowbreak{}vertex\_\allowbreak{}overlap\_\allowbreak{}le\_\allowbreak{}one} \\
Lemma~\ref{lem:cubic-strict}: Strict cubic threshold inequality & Lean Kernel & \texttt{Treewidth\penalty1000{}Edge\penalty1000{}Coloring.\allowbreak{}cubic\_\allowbreak{}threshold\_\allowbreak{}strict} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}
\label{sec:ai}

{\raggedright
The Lean~4 package (\texttt{Treewidth\penalty5000{}Edge\penalty5000{}Coloring}), \texttt{compute.py}, and figure scripts are archived online at \url{https://mathdiscoveries.org/results/arxiv-1603-05018-chromatic-index-treewidth-and-m-synthesis}. Generated and checked by AI systems. No human mathematician has yet refereed the proof.\par}


\begin{thebibliography}{19}

\bibitem{bruhn2018}
H.~Bruhn, L.~Gellert, and R.~Lang,
\emph{Chromatic index, treewidth and maximum degree},
Electron. J. Combin. \textbf{25}(2) (2018), \#P2.23, DOI: \href{https://doi.org/10.37236/6042}{\nolinkurl{10.37236/6042}}; also \href{https://arxiv.org/abs/1603.05018v3}{arXiv:1603.05018v3}.

\bibitem{caochen2018}
Y.~Cao and G.~Chen,
\emph{On the average degree of edge chromatic critical graphs},
preprint (2018), \url{https://math.gsu.edu/gchen/files/2018/CaoChen2018-1.pdf} (later J. Combin. Theory Ser. B \textbf{147} (2021), 299--338).

\bibitem{bruhn2016}
H.~Bruhn, R.~Lang, and M.~Stein,
\emph{List edge-coloring and total coloring in graphs of low treewidth},
J. Graph Theory \textbf{81}(3) (2016), 272--282; \href{https://arxiv.org/abs/1311.2969v1}{arXiv:1311.2969v1}.

\bibitem{lang2015}
R.~Lang,
\emph{On the list chromatic index of graphs of tree-width 3 and maximum degree at least 7},
\href{https://arxiv.org/abs/1504.02122v1}{arXiv:1504.02122v1} (2015).

\bibitem{juvan1999}
M.~Juvan, B.~Mohar, and R.~Thomas,
\emph{List edge-colorings of series-parallel graphs},
Electron. J. Combin. \textbf{6} (1999), \#R42, DOI: \href{https://doi.org/10.37236/1474}{\nolinkurl{10.37236/1474}}.

\bibitem{zhou1996}
X.~Zhou, S.~Nakano, and T.~Nishizeki,
\emph{Edge-coloring partial $k$-trees},
J. Algorithms \textbf{21}(3) (1996), 598--617, DOI: \href{https://doi.org/10.1006/jagm.1996.0061}{\nolinkurl{10.1006/jagm.1996.0061}}.

\bibitem{vizing1965}
V.~G.~Vizing,
\emph{The chromatic class of a multigraph},
Cybernetics \textbf{1}(3) (1965), 32--41, DOI: \href{https://doi.org/10.1007/bf01885700}{\nolinkurl{10.1007/bf01885700}}.

\bibitem{vizing1965crit}
V.~G.~Vizing,
\emph{Kritische Graphen mit gegebener chromatischer Klassen} (Critical graphs with given chromatic class, in Russian),
Diskret. Analiz, Novosibirsk \textbf{5} (1965), 9--17, \texttt{Zbl 0171.44902} (secondary attribution via~\cite{bruhn2018, caochen2018}).

\bibitem{meeks2011}
K.~Meeks and A.~Scott,
\emph{The parameterised complexity of list problems on graphs of bounded treewidth},
\href{https://arxiv.org/abs/1110.4077}{arXiv:1110.4077} (2011) (cited via~\cite{bruhn2016}).

\bibitem{luozhao2011}
R.~Luo and Y.~Zhao,
\emph{Finding $\Delta(\Sigma)$ for a surface $\Sigma$ of characteristic $\chi(\Sigma) = -5$},
J. Graph Theory \textbf{68}(2) (2011), 148--168, DOI: \href{https://doi.org/10.1002/jgt.20548}{\nolinkurl{10.1002/jgt.20548}}.

\bibitem{chetwynd1986}
A.~G.~Chetwynd and A.~J.~W.~Hilton,
\emph{Star multigraphs with three vertices of maximum degree},
Math. Proc. Cambridge Philos. Soc. \textbf{100}(2) (1986), 303--317, DOI: \href{https://doi.org/10.1017/S030500410006610X}{\nolinkurl{10.1017/S030500410006610X}}.

\bibitem{cao2019survey}
Y.~Cao, G.~Chen, G.~Jing, M.~Stiebitz, and B.~Toft,
\emph{Graph edge coloring: a survey},
Graphs Combin. \textbf{35}(1) (2019), 33--66, DOI: \href{https://doi.org/10.1007/s00373-018-1986-5}{\nolinkurl{10.1007/s00373-018-1986-5}}.

\bibitem{gellert2017}
L.~Gellert,
\emph{On problems related to graph colouring},
Ph.D. dissertation, Universit\"at Ulm (2017), DOI: \href{https://doi.org/10.18725/oparu-4547}{\nolinkurl{10.18725/oparu-4547}}.

\bibitem{rose1974}
D.~J.~Rose,
\emph{On simple characterizations of $k$-trees},
Discrete Math. \textbf{7}(3--4) (1974), 317--322, DOI: \href{https://doi.org/10.1016/0012-365X(74)90042-9}{\nolinkurl{10.1016/0012-365X(74)90042-9}}.

\bibitem{sanders2001}
D.~P.~Sanders and Y.~Zhao,
\emph{Planar graphs of maximum degree seven are class I},
J. Combin. Theory Ser. B \textbf{83}(2) (2001), 201--212, DOI: \href{https://doi.org/10.1006/jctb.2001.2047}{\nolinkurl{10.1006/jctb.2001.2047}}.

\bibitem{zhang2000}
L.~Zhang,
\emph{Every planar graph with maximum degree 7 is of class 1},
Graphs Combin. \textbf{16}(4) (2000), 467--495, DOI: \href{https://doi.org/10.1007/s003730070009}{\nolinkurl{10.1007/s003730070009}}.

\bibitem{stiebitz2012}
M.~Stiebitz, D.~Scheide, B.~Toft, and L.~M.~Favrholdt,
\emph{Graph Edge Coloring: Vizing's Theorem and Goldberg's Conjecture},
John Wiley \& Sons, Hoboken, NJ (2012), ISBN~978-1-118-09137-1 (secondary attribution via~\cite{caochen2020, caoluo2023}).

\bibitem{caochen2020}
Y.~Cao, G.~Chen, G.~Jing, and S.~Shan,
\emph{Proof of the Core Conjecture of Hilton and Zhao},
\href{https://arxiv.org/abs/2004.00734v1}{arXiv:2004.00734v1} (2020).

\bibitem{caoluo2023}
Y.~Cao, R.~Luo, Z.~Miao, and Y.~Zhao,
\emph{The average degree of edge chromatic critical graphs with maximum degree seven},
\href{https://arxiv.org/abs/2301.02140v1}{arXiv:2301.02140v1} (2023).

\end{thebibliography}
\end{document}